\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=30mm]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Real}{\operatorname{Re}}
\title{Recovering half-lattice laws from absolute partial-sum means}
\author{requirebuzz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
An arbitrary real increment law is determined by its absolute partial-sum means whenever the target law is symmetric, moment-determinate, and supported on a nontrivial half-shift of its maximal lattice. This answers the question of Braverman, Mallows and Shepp for sums of any odd number of symmetric Bernoulli variables, with no symmetry or higher moment assumption on a competing law. Superpolynomial agreement along arbitrarily late and arbitrarily long consecutive blocks already suffices. The proof first recovers the half-shift and span from asymptotic oscillations, then uses separate Fourier contributions at zero and at the shifted-lattice peaks to distinguish the even moments from the squared odd moments of the competitor.
\end{abstract}

For a real law \(X\), let
\[
 A_n(X)=\E|X_1+\cdots+X_n|,\qquad n\ge1,
\]
where the increments are independent with that law. A nondegenerate lattice law has maximal span \(h\) if \(h>0\) is the largest number such that the law is supported on some \(a+h\Z\). We say that it has a half-shift when \(a\equiv h/2\pmod h\).

\begin{theorem}\label{thm:main}
Let \(Y\) be nondegenerate, symmetric about zero, moment-determinate, and have finite moments of all orders and a half-shift of its maximal lattice. Let \(D\) contain consecutive integer intervals whose starting points and lengths both tend to infinity. If \(A_n(X)\) is finite on \(D\) and
\[
 A_n(X)-A_n(Y)=o(n^{-q})\qquad(n\to\infty,\ n\in D)
\]
for every \(q>0\), then \(X\) and \(Y\) have the same law.
\end{theorem}

\begin{corollary}
The sum of any odd number of independent symmetric \(\{-1,1\}\)-valued variables is determined among all real increment laws by its absolute partial-sum means.
\end{corollary}

Indeed, the Bernoulli sums in the corollary have maximal span two, odd support, and bounded support, which implies moment determinacy. The case of one increment was known; Braverman, Mallows and Shepp explicitly asked about \(3,5,\ldots\) on p.~245 of \cite{BMS}. They also give nonuniqueness for even sums. The subsequent work \cite{IC} concerns determination of symmetric laws. The theorem here does not claim uniqueness for unshifted lattices or normal targets.

\section{Detecting the shift}
Write \(\phi(u)=\E e^{iuX}\). The absolute-value Fourier identity gives
\begin{equation}\label{eq:A}
 A_n(X)=\frac{1}{\pi}\int_{\R}
       \frac{1-\Real\phi(u)^n}{u^2}\,du .
\end{equation}
The identity follows from \(\int_{\R}(1-\cos v)v^{-2}\,dv=\pi\), scaling, and Tonelli's theorem.

\begin{lemma}\label{lem:peaks}
Suppose \(\E X=0\) and \(0<\sigma^2=\E X^2<\infty\). Put \(B_n=\sqrt n\,\Delta^2 A_n(X)\), with \(\Delta A_n=A_{n+1}-A_n\). For a nonlattice law, \(B_n\to0\). For a lattice law, let \(T=2\pi/h\) and \(\theta=aT\) modulo \(2\pi\). Then
\begin{equation}\label{eq:peaks}
 B_n=-\frac{\sqrt{2\pi}}{\pi\sigma T^2}
       \sum_{k\ne0}\frac{e^{ikn\theta}(1-e^{ik\theta})^2}{k^2}
       +o(1).
\end{equation}
For each nonzero frequency \(\beta\) modulo \(2\pi\), the weighted mean of \(B_n e^{-in\beta}\) over blocks whose starting points and lengths tend to infinity is
\[
 -\frac{\sqrt{2\pi}(1-e^{i\beta})^2}{\pi\sigma T^2}
 \sum_{\substack{k\ne0\\k\theta\equiv\beta\ (2\pi)}}\frac{1}{k^2}.
\]
In particular each nonzero frequency in the subgroup generated by \(\theta\) occurs with a nonzero coefficient.
\end{lemma}

\begin{proof}
The points where \(|\phi|=1\) form a closed additive subgroup: they are exactly the \(u\) for which \(e^{iuX}\) is constant almost surely. The subgroup is proper by nondegeneracy. If it is nontrivial it equals \(T\Z\), corresponding to the maximal lattice; then \(\phi(kT+u)=e^{ik\theta}\phi(u)\).
At zero, \(\phi(u)=1-\sigma^2u^2/2+o(u^2)\) and \(|\phi(u)|\le e^{-cu^2}\) for small \(|u|\). The integral for \(\Delta^2 A_n\) has integrand \(-\pi^{-1}\Real[\phi^n(1-\phi)^2]/u^2\).
The origin contributes \(o(n^{-1/2})\) since \(1-\phi(u)=O(u^2)\); a fixed nonzero peak contributes the term in \eqref{eq:peaks} after setting \(u=kT+z/\sqrt n\) and using dominated convergence, factoring out \(e^{ikn\theta}\). On compact sets away from the peaks there is exponential decay.

For the tails, choose \(L>0\) small and set \(W(u)=(1-|u|/L)_+\). Its Fourier transform is nonnegative. With \(m=2\lfloor n/2\rfloor\), \(|\phi|^m\) is the characteristic function of a sum of \(m/2\) independent differences of copies of \(X\), and it is pointwise nonnegative. Fourier inversion or direct integration against that difference law gives
\[
 \int |\phi(u)|^mW(u-x)\,du
 \le \int |\phi(u)|^mW(u)\,du=O(n^{-1/2})
\]
uniformly in \(x\): the translated window inserts a cosine bounded above by one against a nonnegative Fourier transform. Cover each tail by intervals of length \(L\), using \(W\ge1/2\) on the centered interval. Summing the weights \(u^{-2}\) gives \(\sqrt n\int_{|u|>R}|\phi(u)|^n u^{-2}\,du=O(R^{-1})\) as \(R\to\infty\). This proves the expansion. It is absolutely convergent. For each fixed nonzero frequency, the average of its exponential over a block of length \(M\) is \(O(M^{-1})\), independently of the starting point. Termwise averaging, with an absolutely summable majorant, yields the claim.
\end{proof}

We next show that the hypotheses of Theorem~\ref{thm:main} imply that \(X\) has mean zero, variance \(\sigma^2=\E Y^2\), and the same maximal half-lattice as \(Y\).
Integrability follows by bounding the sum of the other increments on an independent event of positive probability. Along the observed indices, \(A_n(X)=O(\sqrt n)\); Jensen's inequality forces \(\E X=0\). Let \(Z=X-X'\) for an independent copy. Its absolute partial-sum means are at most \(2A_n(X)\). If \(\E Z^2=\infty\), Fatou's lemma applied to \((1-\cos(uZ))/u^2\) gives
\((1-|\phi(u)|^2)/u^2\to\infty\) as \(u\to0\). Thus \(|\phi(t/\sqrt n)|^{2n}\to0\) for each \(t\ne0\). After rescaling \eqref{eq:A} for \(Z\), a second application of Fatou gives \(\liminf A_n(Z)/\sqrt n=\infty\), contradicting the observations. Finiteness of \(\E Z^2\) implies finiteness of \(\E X^2\), by restricting \(X'\) to an independent bounded event of positive probability. The central limit theorem and uniform integrability (from the bounded second moments of the normalized sums) now give equality of the variances by comparing along \(D\).

For \(Y\) the sole nonzero frequency in Lemma~\ref{lem:peaks} is \(\pi\), with nonzero coefficient. In each observation block, discard the last two indices so that \(\Delta^2\) can be taken. The resulting differences \(B_n(X)-B_n(Y)\) tend to zero uniformly along the retained indices. The block means identify the frequency sets, so \(X\) is a lattice law with \(\theta=\pi\). At \(\pi\), the coefficient is a fixed nonzero multiple of \(h^2/\sigma\). Therefore the spans agree.

For completeness, the three-Bernoulli case has a shorter conclusion if all \(A_n\) agree. With the common odd support, \(A_1(X)=3/2\) and \(\E X^2=3\) imply \(\E[(|X|-1)(|X|-3)]=0\). Nonnegativity on odd integers forces \(|X|\in\{1,3\}\) and the prescribed absolute-value law. If \(\phi=f+ig\), then \(f\) is the three-Bernoulli characteristic function and \(A_2(X)-A_2(Y)=\pi^{-1}\int g(u)^2/u^2\,du\). Thus \(g=0\).

\section{Moment induction}
Rescale both laws to maximal span two, let \(f\) be the real characteristic function of \(Y\), and write \(\phi=a+ib\). Both characteristic functions change sign under a shift by \(\pi\). On \(I=[-\pi/2,\pi/2]\), folding \eqref{eq:A} yields
\begin{align}
 D_n &: = A_n(X)-A_n(Y)\notag\\
 &= -\pi^{-1}\int_I [W_0(u)+(-1)^nW_1(u)]
                   \Real(\phi(u)^n-f(u)^n)\,du,\label{eq:fold}
\end{align}
where \(W_j(u)=\sum_{\ell\in\Z}(u+(2\ell+j)\pi)^{-2}\), \(j=0,1\). Near zero, \(W_0(u)=u^{-2}+O(1)\), and \(W_1\) is smooth with \(W_1(0)>0\). Outside any fixed neighborhood of zero in \(I\), the characteristic functions have modulus uniformly less than one.

The induction at stage \(k\ge1\) assumes that \(X\) has finite absolute moments through order \(2k\), that its even moments through that order agree with \(Y\), and that every odd moment of order less than \(k+2\) is zero. These statements hold for \(k=1\). We prove finiteness and matching at order \(2k+2\) and, for odd \(k\), the vanishing of the odd moment at order \(k+2\).

\subsection{Finiteness of the next moment}
Let
\[
 R_k(x)=(-1)^{k+1}\left(\cos x-
        \sum_{j=0}^k\frac{(-1)^j x^{2j}}{(2j)!}\right),
 \qquad
 Q_k(x)=\sin x-\sum_{j=0}^{k-1}\frac{(-1)^j x^{2j+1}}{(2j+1)!}.
\]
Then
\begin{equation}\label{eq:R}
 R_k(x)\asymp\frac{|x|^{2k+2}}{1+x^2},
 \qquad |Q_k(x)|^2\lesssim |x|^{2k}R_k(x).
\end{equation}
Indeed \(R_1''=1-\cos x\) and \(R_k''=R_{k-1}\) for \(k\ge2\), giving strict positivity off zero. Taylor asymptotics at zero and the leading polynomial at infinity give the first comparison. Taylor's bound at zero and \(Q_k(x)=O(|x|^{2k-1})\) at infinity give the second.

Suppose that the next moment is infinite, and put
\[
 L_n=\E\frac{|X|^{2k+2}}{1+X^2/n}\ \uparrow\ \infty.
\]
For \(u=z/\sqrt n\), comparison \eqref{eq:R} shows that
\(n^{k+1}\E R_k(uX)/L_n\) is at most
\(C(|z|^{2k}+|z|^{2k+2})\), and bounded below by a positive constant on \(1\le z\le2\). This follows by comparing \((1+X^2/n)/(1+z^2X^2/n)\) with \(\max(1,z^{-2})\); on that compact interval the reverse bound is uniform. The corresponding normalized expression for \(Y\) tends to zero at each \(z\), and is at most \(C|z|^{2k+2}/L_n\). By the even-moment identities,
\[
 a(u)-f(u)=(-1)^{k+1}\bigl(\E R_k(uX)-\E R_k(uY)\bigr).
\]

The polynomial part of \(b\) through degree \(2k-1\) only contains monomials of odd degree at least \(k+2\). The remaining part obeys
\[
 |\E Q_k(uX)|^2=o\bigl(|u|^{2k}\E R_k(uX)\bigr)
 \qquad (u\to0).
\]
To see this, apply Cauchy--Schwarz and \eqref{eq:R} on \(|X|>M\); the constant is at most a fixed multiple of the tail \(2k\)-th moment. On \(|X|\le M\) the square is \(O_M(|u|^{4k+2})\), negligible since \(\E R_k(uX)/|u|^{2k+2}\to\infty\) by Fatou. Sending \(M\) to infinity proves the assertion. The same calculation without the truncation gives a global bound with \(O\) in place of \(o\). Consequently
\[
 n^{k+2} b(z/\sqrt n)^2/L_n\longrightarrow0
\]
for each fixed \(z\), with a uniform polynomial bound vanishing to at least second order at zero for \(|z|\le\delta\sqrt n\). For the residual term this uses \(n^{1-k}\le1\), and for each polynomial term of degree \(j\ge k+2\) it uses \(n^{k+2-j}\le1\).

Near zero we may take \(a,f>0\) and \(\max(|\phi|,|f|)\le e^{-cu^2}\). Taylor expansion along \(a+isb\), \(0\le s\le1\), gives
\[
 |\Real\phi^n-a^n|\le\tfrac12 n(n-1)b^2 e^{-c(n-2)u^2}.
\]
On the other hand,
\[
 a^n-f^n=n(a-f)\int_0^1(va+(1-v)f)^{n-1}\,dv.
\]
After setting \(u=z/\sqrt n\), the integral tends to \(e^{-\sigma^2z^2/2}\) and is bounded by a Gaussian for large \(n\). Choose even \(n\) arbitrarily late in observation blocks. Multiply \eqref{eq:fold} by \(n^{k-1/2}/L_n\). The imaginary-part error tends to zero by the polynomial bound and Gaussian decay; the \(Y\) remainder does likewise. Indeed \(W_0(z/\sqrt n)/n=z^{-2}+O(1/n)\) in the local region and \(W_1(z/\sqrt n)/n=O(1/n)\). Up to a fixed sign the remaining integral is nonnegative and bounded away from zero, by restricting it to \(1\le z\le2\). Parts outside the local region are exponentially small. This contradicts the observed error, and proves finiteness.

\subsection{Separating even and odd moments}
Define
\[
 A=\frac{(-1)^{k+1}(\E X^{2k+2}-\E Y^{2k+2})}{(2k+2)!};
 \qquad
 B=\begin{cases}
 (-1)^{(k+1)/2}\E X^{k+2}/(k+2)!, & k\text{ odd},\\
 0, & k\text{ even}.
 \end{cases}
\]
Moment expansions give \(a-f=A u^{2k+2}+o(u^{2k+2})\) and
\(b=B u^{k+2}+o(u^{k+2})\). Using the preceding estimates and Taylor expansion to second order in \(b\), for fixed \(z\) we obtain
\begin{equation}\label{eq:P}
 n^k\Real\bigl(\phi(z/\sqrt n)^n-f(z/\sqrt n)^n\bigr)
 \ \longrightarrow\ e^{-\sigma^2 z^2/2} P(z),\quad
 P(z)=A z^{2k+2}-\tfrac12 B^2 z^{2k+4}.
\end{equation}
Specifically the quadratic contribution is \(-n(n-1)b^2a^{n-2}/2\); the next-order bound is \(O(n^3|b|^3)\), which vanishes after rescaling since \(n|b|=O(n^{-k/2})\) at fixed \(z\). The bounds \(|a-f|\le C|u|^{2k+2}\), \(|b|\le C|u|^{k+2}\) yield a polynomial times a Gaussian dominating the scaled difference locally, also after multiplication by \(z^{-2}\). The limit and domination are unchanged if exponent \(n\) is replaced by \(n+j\) for a fixed \(j\ge0\).

Take arbitrarily large even \(n\) in observation blocks with \(n+k+2\) still in the block. Scaling \eqref{eq:fold} by \(n^{k-1/2}\) gives
\[
 \int_{\R} e^{-\sigma^2z^2/2}P(z)\,\frac{dz}{z^2}=0.
\]
For a second relation, take the \(m=k+2\) forward difference in \eqref{eq:fold}. The \(W_0\) term, for either law separately near zero, is bounded in absolute value by a constant times
\(\int e^{-cn u^2}|u|^{2m-2}\,du=O(n^{1/2-m})\); the rest is exponentially small. The \(W_1\) factor replaces the power by \((-1)^{n+m}\phi^n(1+\phi)^m\), or the analogous expression for \(f\). Expand the positive binomial and use \eqref{eq:P} for each fixed shift. Scaling by \(n^{k+1/2}\) kills the \(W_0\) contribution, while the \(W_1\) term yields
\[
 \int_{\R} e^{-\sigma^2z^2/2}P(z)\,dz=0
\]
since \(2^mW_1(0)>0\). The observed \(D_n\) and its fixed-order differences vanish under both scalings. With \(I_j=\int_{\R} e^{-\sigma^2z^2/2}z^{2j}\,dz\), the two relations are
\[
 AI_k-\tfrac12B^2I_{k+1}=AI_{k+1}-\tfrac12B^2I_{k+2}=0.
\]
Strict Cauchy--Schwarz gives \(I_k I_{k+2}>I_{k+1}^2\); thus \(A=B=0\). This completes the induction, and moment determinacy of \(Y\) proves Theorem~\ref{thm:main}.

\noindent AI assistance was used.
\end{document}